\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\RequirePackage[unicode,bookmarksnumbered,pdfdisplaydoctitle,
  colorlinks,allcolors=kiwilink]{hyperref}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{inputthm}{Theorem}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\provenance}{\declaration{Provenance and use of AI}}
\newcommand{\funding}{\Needspace{3\baselineskip}\declaration{Funding and competing interests}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\kiwirunningheads
\usepackage{tikz}

\kiwititle{Translinearity and merge-width}{Translinearity implies bounded merge-width}
\kiwiauthor
\date{January 2, 2027}

\begin{document}
\begin{abstract}
We prove that a class of finite graphs has bounded merge-width
if every first-order transduction of the class has linear neighbourhood
complexity. We also derive this linear bound from the dense analogue
of bounded expansion. Together with known implications these results
characterize bounded merge-width and bounded flip-width, confirming
conjectures of Bonamy and Geniet and of Dreier and Toruńczyk. The main
step bounds the number of events in an adaptive process. At each event
we separate two rows of the adjacency matrix by probing a few columns.
Each event gives an edge whose endpoints have a small separator in
the graph of later events. This permits a simultaneous construction
of nested vertex sets at all scales.
\end{abstract}
\maketitle

\section{Introduction}

Bounded expansion is a central sparsity condition in structural graph
theory. A graph class has bounded expansion if, for each fixed
$r$, its depth-$r$ minors have uniformly bounded average degree.
Such minors arise by contracting disjoint connected subgraphs of
radius at most $r$ in a subgraph and removing loops and parallel edges.
One way to extend this property to dense graphs is to ask what sparse
graphs can be defined in them. Two other approaches measure how well
one can control short paths, either by merging groups of vertices
while recording exceptional pairs (merge-width), or by complementing
adjacencies between groups in a pursuit game (flip-width).

Dreier and Toruńczyk~\cite[Conjecture~1.17]{ref2} conjectured that
these three approaches define the same graph classes. They recorded
the weakly sparse and ordered cases. Bonamy and Geniet
\cite[Conjecture~1.7]{ref1} conjectured that a class has bounded
merge-width if and only if every class obtainable from it by a
first-order transduction has linear neighbourhood complexity.
In other words, the neighbourhoods in each such class induce only
$O(|X|)$ distinct traces on every nonempty vertex set $X$.
Dreier, Gajarský and Pilipczuk~\cite[Corollary~2]{DGP}
proved this characterization for monadically stable classes,
calling the counting condition \emph{inherently linear neighborhood
complexity}. Dreier, Mählmann, Pilipczuk and Toruńczyk (DMPT)
\cite[Theorem~9.2]{ref6} obtained a polylogarithmic merge-width
bound under this condition in general. Our aim is a bound independent
of the order of the graph.

One reason to seek this equivalence comes from first-order model
checking. Dreier and Toruńczyk~\cite[Theorem~1.11]{ref2} give a
fixed-parameter tractable algorithm on classes of bounded merge-width when
a construction sequence of suitably bounded width is supplied.
Dreier, Mählmann and Toruńczyk~\cite{DMT} have since given a
fixed-parameter tractable algorithm on all monadically dependent
classes without that input. They point to (TL) $\Rightarrow$ (MW)
as a possible step towards computing bounded-width sequences
\cite[Section~2]{DMT}.
Theorem~\ref{th:main} characterizes the structural hypothesis both
by counting neighbourhoods and by examining sparse transductions.

All graphs are finite, undirected and simple. We use first-order
transductions as in \cite{ref2}. A transduction allows arbitrary
interpretations of a fixed finite list of unary predicates, defines
adjacency by a fixed binary first-order formula (symmetrized, with
loops removed), and takes an arbitrary induced subgraph. A class
$\mathcal D$ is \emph{transducible from} $\mathcal C$ if some fixed
transduction has every graph of $\mathcal D$ among its outputs on
graphs of $\mathcal C$. We allow nonhereditary input classes.

A class is \emph{weakly sparse} if there is a $t$ such that no graph
in the class contains $K_{t,t}$ as a subgraph. It has \emph{linear neighbourhood complexity} if some $c$
bounds the number of distinct sets $N(v)\cap X$ by $c|X|$ for each
graph in the class and each nonempty set $X$ of its vertices.
We use open neighbourhoods. In both width conditions (defined in Section~\ref{sec:defs}) the bound is
uniform over the class for each fixed radius separately.

\Needspace{10\baselineskip}
\begin{theorem}\label{th:main}
For every graph class $\mathcal C$ the following are equivalent.
\begin{itemize}
\item[(MW)] $\mathcal C$ has bounded merge-width.
\item[(FW)] $\mathcal C$ has bounded flip-width.
\item[(DBE)] $\mathcal C$ belongs to the dense analogue of bounded expansion~\cite[Section~7]{GPT}, that is, every weakly sparse class transducible from $\mathcal C$ has bounded expansion.
\item[(TL)] $\mathcal C$ is \emph{translinear}~\cite[Definition~9.1]{ref6}, that is, every class transducible from $\mathcal C$ has linear neighbourhood complexity.
\end{itemize}

\end{theorem}

In (TL) the linear constant may depend on the transduction.
Theorem~\ref{th:main} confirms both conjectures above and also
Toruńczyk's conjecture (DBE) $\Rightarrow$ (FW)
\cite[Conjecture~11.4]{ref3}. The implications
(MW) $\Rightarrow$ (FW) $\Rightarrow$ (DBE) are known
\cite[discussion of Conjecture~1.17]{ref2}. Also (MW) implies
(TL) by \cite[Corollary~1.13]{ref2} and \cite[Theorem~1.5]{ref1}.

We prove (TL) $\Rightarrow$ (MW) in Sections~\ref{sec:defs}--\ref{sec:width}.
Julien Duron discussed translinearity in April 2026~\cite{ref4}
and announced a characterization of the dense analogue by linear
neighbourhood complexity in May~\cite{ref5}. Section~\ref{sec:dense}
includes a proof of (DBE) $\Rightarrow$ (TL), completing the cycle.

Both proofs appear in the version merged into my repository on
14 December 2026 (commit \texttt{3118f7bb}). Several related results
followed. The notes~\cite{SB}, dated 23 December, give the equivalence
of (TL) and (DBE) for transductions allowing a fixed number of copies.
Poonacha's Lean proof~\cite{AP}, dated 27 December, establishes the
equivalence of (MW) and (FW). Peng and Wu~\cite{PW}, whose first
version appeared on 30 December, obtain (MW) from a density bound
on graphs whose $1$-subdivisions are transduced. Their current version
gives all four equivalences and a cubic-time construction for each
fixed radius. They also report a Lean formalization of their numbered
results. Both constructions choose nested vertex sets at all
levels together. Peng and Wu use a density bound for pairs of
definable maps. We count adaptive events using separators in the
graph of later events.

\subsection{Plan of the construction}
We build nested sets $V=B_0\supseteq B_1\supseteq\cdots\supseteq
B_m=\varnothing$, at least halving in size at every step. Each $B_i$
defines a partition $T_1(B_i)$ by making its elements singletons
and grouping the remaining vertices by their neighbourhoods on $B_i$.
These partitions will witness bounded width. Following DMPT~\cite{ref6},
we want vertices in each new part to have nearly identical adjacency
on a finer partition associated with $B_{i-1}$. In the DMPT approach
one loss comes from a bound on alternations in a vertex order.
Another comes from combining logarithmically many sets to enforce
nesting.

When two vertices in one new part disagree too often, we select the
pair and a set of columns of the adjacency matrix on which their
rows disagree. We call this an \emph{event}. A small number of these
columns, the \emph{probes}, suffice to separate the two rows. We add
the corresponding vertices to $B_i$. The challenge is to count these
events as $B_{i-1}$ itself grows.
After all choices have been made, we partition the vertices into
clusters of small neighbourhood diameter (Section~\ref{sec:static}).
Each event gives an edge between clusters. In the graph of
\emph{later} edges, a bounded number of clusters separates the two
endpoints. This bounds the number of edges even for adaptive choices
(Section~\ref{sec:online}). We can therefore run the construction at
all levels simultaneously, propagating each addition to the finer
levels (Section~\ref{sec:nested}).

\section{Partitions and width}\label{sec:defs}

We work with a nonempty graph $G$ on $V$. The empty graph has
width zero by convention.

\begin{definition}[Types, {\cite[Section~5]{ref6}}]
For $A\subseteq V$, the partition $T_1(A)$ has singleton parts
for vertices of $A$ and groups the rest by equality of $N(v)\cap A$.
For $j\ge1$, the partition $T_{j+1}(A)$ refines $T_j(A)$ by recording
two bits for every part $P$ of $T_j(A)$. They indicate whether $v$
is complete to $P\setminus\{v\}$ and whether it is anticomplete
to this set. Both bits are true for the empty remainder.
\end{definition}

If $A\subseteq A'$, then $T_j(A')$ refines $T_j(A)$. This follows by
induction because each bit on a part is the conjunction of the
corresponding bits on its finer pieces. We will use the following
bound on the number of parts.

\begin{inputthm}[{\cite[Corollary~B.2]{ref6}}]\label{th:growth}
If $\mathcal C$ is translinear, then for every fixed $j\ge1$ there is
$b_j$ such that $|T_j(A)|\le b_j|A|$ for every $G\in\mathcal C$
and every nonempty $A\subseteq V(G)$.
\end{inputthm}

\begin{definition}[Flips and balls]
For a partition $\mathcal P$ of $V$, a $\mathcal P$-flip of $G$
chooses for each unordered pair of parts, possibly equal, whether
to complement adjacency between their distinct vertices. The
radius-$r$ flip ball of $u$ is the intersection of the ordinary
closed radius-$r$ balls of $u$ in all $\mathcal P$-flips.
A $w_0$-flip is a flip for some partition into at most $w_0$ parts.
\end{definition}

In the flip-width game~\cite{ref3} the runner starts at any vertex
and $G_0=G$. At round $i$, the flipper announces a $w_0$-flip $G_i$
of $G$. The runner moves along a path of length at most $r$ in
$G_{i-1}$. The flipper wins if the new position is isolated in $G_i$.
The radius-$r$ flip-width is the least $w_0$ allowing a winning strategy.

\begin{definition}[Partition sequence]
A partition sequence $\mathcal P_0,\ldots,\mathcal P_m$ coarsens
from singletons to the one-part partition. Its radius-$r$ width is
the maximum, over $i\ge1$ and $u\in V$, of the number of parts of
$\mathcal P_{i-1}$ met by the radius-$r$ flip ball of $u$ for
$\mathcal P_i$. Minimizing over sequences gives the radius-$r$
partition width.
\end{definition}

A bound for ordinary balls in a single suitable flip at a transition
suffices, since the flip ball is contained in each of these balls.

\begin{definition}[Merge sequence]
A merge sequence augments a partition sequence by increasing sets
$E_0\subseteq\cdots\subseteq E_m\subseteq\binom V2$ of resolved
pairs. For each pair of parts of $\mathcal P_i$, possibly equal,
all pairs between them outside $E_i$ must have the same adjacency.
The radius-$r$ width counts parts of $\mathcal P_{i-1}$ met by
closed radius-$r$ balls in $(V,E_i)$, using all pairs resolved
after step $i$. We take the maximum over transitions and centres,
then minimize over sequences to obtain radius-$r$ merge-width.
\end{definition}

Write $\pi_G(w_0)$ for the maximum number of distinct $N(v)\cap X$
over sets $X\subseteq V$ of size at most $w_0$. The next result reduces
our task to bounding partition width, since $\pi_G(w_0)\le2^{w_0}$.

\begin{inputthm}[{\cite[Theorem~5.1]{ref7}, \cite[Theorem~3.5]{ref6}}]\label{th:conversion}
If $G$ has radius-$(6r+1)$ partition width at most $w_0$, then it
has radius-$r$ merge-width at most $w_0\pi_G(w_0)$.
\end{inputthm}

\section{Static clusters on an arbitrary column set}
\label{sec:static}

Let $\mathcal C$ be translinear and $G\in\mathcal C$. We view its
adjacency matrix as a family of binary rows $N(v)$, with one column
for each vertex and zeros on the diagonal. The trace of a row on
columns $Y$ is $N(v)\cap Y$. Since the identity is a transduction,
there is an integer $a=a(\mathcal C)\ge1$ such that
$|T_1(Y)|\le a|Y|$ for every nonempty $Y$. We have added one to
the linear complexity constant to allow for the singletons.
The VC dimension of these rows, the largest size of a column set on
which all traces occur, is bounded by a constant $d\ge1$, since
$2^s\le as$ for each shattered set of size $s\ge1$.

\begin{lemma}[Unit distances, {\cite{HLW}}]\label{lem:unit}
Let $\mathcal F$ be a family of distinct binary rows of VC dimension
at most $d$. Join rows that differ in one column. The resulting graph
has at most $d|\mathcal F|$ edges. If rows have nonnegative integer
weights and each edge has the smaller of its endpoint weights, the
total edge weight is at most $d$ times the total row weight.
\end{lemma}
\begin{proof}
Write $e(\mathcal F)$ for the edge count. We induct on the number
of columns. There are no edges if there are no columns or the
dimension is zero.
Splitting according to the last entry and erasing it yields families
$\mathcal F_0,\mathcal F_1$. Set $U=\mathcal F_0\cup\mathcal F_1$
and $I=\mathcal F_0\cap\mathcal F_1$. Then
\[
 e(\mathcal F)=e(\mathcal F_0)+e(\mathcal F_1)+|I|
 \le e(U)+e(I)+|I|.
\]
Every projected edge counted twice is also an edge of $I$.
The dimension of $U$ is at most $d$, and any set shattered by $I$
extends to one shattered by $\mathcal F$ by adding the last column.
Thus the bound is $d|U|+(d-1)|I|+|I|=d|\mathcal F|$.
For the weighted version we sum this bound over subfamilies of rows
of weight at least $j$ for positive integers $j$.
\end{proof}

\begin{lemma}[Projection]\label{lem:proj}
Let $\mathcal F$ be a family of distinct rows on $N$ columns with VC
dimension at most $d$. On a uniformly random $s$-subset of columns,
$0\le s<N$, group rows by agreement and choose a uniform representative
in each group. Then
\[
\mathbb E\sum_{F\in\mathcal F}|F\triangle\operatorname{rep}(F)|
 \le \frac{2d(N-s)}{s+1}|\mathcal F|.
\]
\end{lemma}
\begin{proof}
We sample one further column uniformly from the remaining $N-s$.
If it splits a group into sizes $b,c$, it contributes $2bc/(b+c)\le
2\min(b,c)$ expected errors. Equivalently, we can expose the
$(s+1)$-set first and drop a uniform column from it. Give each
distinct trace on this set weight equal to its multiplicity. Each
nontrivial split corresponds to a unit-distance edge on the traces
and occurs for exactly one dropped column. Their VC dimension is
at most $d$. Lemma~\ref{lem:unit} bounds the expected errors on the
dropped column by $2d|\mathcal F|/(s+1)$. Multiplying by $N-s$
proves the result. See also \cite[Lemma~8]{ref8}.
\end{proof}

The following partition will be used to count events after all
their columns have been revealed. It controls both distances within
parts and the number of parts split by one column.

\begin{lemma}[Static partition]\label{lem:static}
For each integer $q\ge2$, put
\[
k=\lceil128da q^2\rceil.
\]
For every $X\subseteq V(G)$ of size $N\ge4q$, there is a partition $\mathcal B$ of all vertices with the following properties.

\begin{itemize}
\item There are at most $2aN/q$ parts.
\item If $u,v$ lie in one part, then $|(N(u)\triangle N(v))\cap X|\le2k^2$.
\item Each $x\in X$ has nonconstant adjacency on at most $2a$ parts.
\end{itemize}
\end{lemma}
\begin{proof}

There are at most $aN$ distinct traces on $X$. By Lemma~\ref{lem:proj}
with $s=\lfloor N/(4q)\rfloor$, some sample and representatives
give total error at most $8daqN$. Let $e(F)$ be the distance of
trace $F$ to its representative. In each sample group we distinguish
all traces with $e(F)>k$ from each other by adding at most their
number of columns. Indeed, each new column can split a remaining
nonsingleton class until all such traces are distinct. We also add
$k+1$ distinct error positions for every trace with $e(F)>k^2$.
The number of extra columns is at most
\[
8daqN\left(\frac1k+\frac{k+1}{k^2}\right).
\]
Since $k\ge128daq^2$, this is at most $3N/(16q)$, so together
with the sample we have used at most $N/q$ columns. If two distinct
traces still agree on all chosen columns, they both have error at most
$k^2$. Indeed, two traces of error above $k$ have been distinguished,
and one of error at most $k$ cannot match the $k+1$ extra error
positions of one above $k^2$ relative to their common representative.
The triangle inequality now gives the diameter bound.

Let $B$ be the set of chosen columns. Whenever some $x\in X$
has nonconstant adjacency on more than $2a$ parts of $T_1(B)$, we
add $x$ to $B$. Such an $x$ lies outside $B$ and splits each of
those parts. Thus $j$ additions give $2aj\le |T_1(B)|\le a|B|$
for the final $B$, whence $|B|\le N/q+|B|/2$. The final partition
$\mathcal B=T_1(B)$ has the claimed size and crossing bound. Refinement
preserves the diameter bound.
\end{proof}

\section{An online separation lemma}
\label{sec:online}

The count of events will follow from a connectivity bound.
We include the standard density argument of Mader~\cite{Mader}.

\begin{lemma}\label{lem:mader}
For $\kappa\ge2$, a graph on $n'$ vertices with no
$\kappa$-vertex-connected subgraph has at most $2\kappa n'$ edges.
\end{lemma}
\begin{proof}
Suppose the bound fails. Choose a subgraph of minimum order
$s\ge2\kappa$ having more than $2\kappa(s-\kappa)$ edges. The starting
graph qualifies because $\binom{n'}2>2\kappa n'$ implies $n'>2\kappa$.
Also $s>2\kappa$, since a simple graph on $2\kappa$ vertices has at
most $\kappa(2\kappa-1)<2\kappa^2$ edges.
Deleting a vertex shows that the minimum degree exceeds $2\kappa$.
A separator of size $c<\kappa$ would give two proper induced sides
covering all edges and overlapping in the separator. Each side
contains a vertex with all its neighbours on that side, so has
order at least $2\kappa$. By minimality their edge counts sum to at
most $2\kappa(s+c-2\kappa)<2\kappa(s-\kappa)$, a contradiction.
Hence the chosen subgraph is itself $\kappa$-connected, contrary
to the hypothesis.
\end{proof}

With $q,k$ as in Lemma~\ref{lem:static}, let
\[
D=8k^2,\qquad w=\left\lceil \log_2(2(aD)^2)\right\rceil,\qquad
\kappa=2aw+2 .
\]
\begin{lemma}[Online separation]\label{lem:online}
Consider a finite sequence of events. The event at time $t$ consists
of two rows $u_t,v_t$ of $G$ and a set $Z_t$ of $D$ columns on
which they disagree. Both the rows and the columns may depend on
all previous events and choices of probes.
\begin{itemize}
\item[(i)] At time $t$, using only the rows of $G$ restricted to $Z_t$,
one can choose at most $w$ probes $W_t\subseteq Z_t$ that separate
every pair of rows differing on at least $D/2$ columns of $Z_t$.
\item[(ii)] Suppose probes are chosen as in (i), all $Z_t$ lie in
a set $X\subseteq V(G)$ of size $N\ge4q$, and
\begin{equation}\label{eq:agree}
 N(u_s)\cap W_t=N(v_s)\cap W_t\qquad(s>t).
\end{equation}
Then there are at most $4\kappa aN/q$ events and at most
$4\kappa awN/q$ probes counted with multiplicity. The set $X$ may
be specified after the last event.
\end{itemize}
\end{lemma}

\begin{proof}
For each $Z_t$, take $w$ independent uniform samples with replacement
and let $W_t$ be their set. At most $(aD)^2$ pairs of traces occur.
Each relevant pair is missed with probability at most $2^{-w}$, so
the probability of any failure is at most $1/2$. Thus a suitable choice always exists at the current event.

Now fix any successful choices satisfying \eqref{eq:agree}.
We apply Lemma~\ref{lem:static} to the final $X$ and associate to
each event the undirected edge joining the parts $C_t,E_t$ of
$\mathcal B$ containing its rows. For every $u\in C_t$ and $v\in E_t$,
the disagreement count on $Z_t$ is at least $D-4k^2=D/2$, by the
two diameter bounds. Consequently the sets of traces of the two
parts on $W_t$ are disjoint. This rules out a loop, and
\eqref{eq:agree} rules out repetitions of the edge.

In the graph of edges \emph{strictly later} than $t$, we delete every part \emph{other than the two endpoints} on which any column of $W_t$ is nonconstant. At most $2aw=\kappa-2$ vertices are deleted. The endpoints are now disconnected. Indeed, each edge on a surviving path would have actual representatives agreeing on $W_t$, by \eqref{eq:agree}. The representatives at each internal vertex of a simple path have the same trace on $W_t$ by constancy there. This would give a common trace at the endpoints, contradicting the disjointness of their trace sets.

Thus the simple graph of all the events has no $\kappa$-vertex-connected subgraph. Otherwise consider the earliest edge of such a subgraph. After those deletions the subgraph is still at least 2-connected, so there is an alternative path avoiding that edge, necessarily a path of later edges.

Lemma~\ref{lem:mader} bounds the number of events by
$2\kappa|\mathcal B|\le4\kappa aN/q$. Each event uses at most $w$
probes, proving the second bound.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.27cm,y=1cm]
 \draw[kiwilink,thick] (0,0) -- (9,0);
 \draw[kiwiaccent,thick] (0,0) .. controls (2,1.55) and (7,1.55) .. (9,0)
 node[pos=.5,above] {first edge};
 \foreach \x in {1,...,8}{
   \node[draw,fill=white,inner sep=3pt] at (\x,0) {$C_{\x}$};
 }
 \node[draw,circle,fill=white] at (0,0) {$L$};
 \node[draw,circle,fill=white] at (9,0) {$R$};
 \foreach \x in {0,...,8}
   \node[below,font=\small] at (\x+.5,-.14) {$p_{\x}$};
\end{tikzpicture}
\caption{Later edges form a path. Each label is a shared trace on
the first probes. At $C_i$ the two incident path edges use different
traces.}\label{fig:cut}
\end{figure}

\begin{remark}\label{rem:cut}
Later edges alone can still connect the endpoints, as illustrated
in Figure~\ref{fig:cut}. On eight columns let $p_j=1^j0^{8-j}$.
Take separate copies of the traces $p_0,p_1$ in $L$, $p_{i-1},p_i$
in $C_i$ and $p_7,p_8$ in $R$. For each cut between consecutive
parts append eight columns equal to zero to its left and one to
its right. These rows and columns form a bipartite graph.

First probe the original eight columns for $p_0\in L,p_8\in R$.
Then for each path edge probe its eight cut columns using the shared
trace shown. The two rows agree on all earlier probes, as in
\eqref{eq:agree}. The intermediate parts allow the shared trace to
change along the path. Deleting the parts mixed on the first probes
except for the endpoints removes this possibility.
\end{remark}

\section{Simultaneous maintenance of nested sets}
\label{sec:nested}

We follow the proof of the Predamping Lemma of DMPT
\cite[Lemma~6.1]{ref6}. We take the least representatives, the
priority scheme, rules R1 and R2, and the count for R1 from that
proof. We change R3 to use Lemma~\ref{lem:online} and run all levels
at once. In the proof of their Damping Theorem \cite[Theorem~8.3]{ref6},
DMPT use $R=T_{r+1}(A\cup S)$. They later take unions to obtain
nested sets \cite[proof of Theorem~4.3]{ref6}. We use
$R=T_{r+1}(A)$ and propagate each addition to $S$ into $A$ immediately.
Thus $S\subseteq A$ throughout, and the size estimates already include
the cost of nesting.

Fix the desired partition radius $r\ge1$. By Theorem~\ref{th:growth},
there is an integer $b\ge1$ with $|T_{r+1}(A)|\le b|A|$ for all
nonempty $A$. Set $H=32b$. With $k,D,w,\kappa$ depending on $q$ as
in Section~\ref{sec:online}, choose $q\ge2$ large enough that
\begin{equation}\label{eq:budget}
 \frac{2ab}{q}+\frac{4\kappa abw}{q}\le\frac18.
\end{equation}
This is possible since $w,\kappa=O_{a,d}(\log q)$.

For a partition $R$ we count parts meeting a disagreement by
\[
 h_R(u,v)=|\{P\in R:P\cap(N(u)\triangle N(v))\ne\varnothing\}|.
\]
This is a pseudometric, since each summand is the discrete metric
on row restrictions to one part. A row $u$ \emph{crosses} $P$ if
adjacency to $u$ is nonconstant on $P$. Here we use ordinary open
adjacency even when $u\in P$.

\begin{proposition}[Nested sets]\label{prop:nested}
With $r,q,k,D,H$ as fixed above, let $G\in\mathcal C$ have
$n\ge1$ vertices and set
$m=1+\lceil\log_2 n\rceil$. There are nested sets
$V=B_0\supseteq\cdots\supseteq B_m=\varnothing$ with
$|B_i|\le |B_{i-1}|/2$ for every $1\le i\le m$.
For each such $i$, put $A=B_{i-1}$, $S=B_i$, $R=T_{r+1}(A)$.
Whenever $|A|\ge4q$ the following hold.
\begin{itemize}
\item Each row $v$ has some $s\in S$ with $h_R(v,s)\le2k^2+2H$.
\item For $u,v$ in the same part of $T_1(S)$, $h_R(u,v)\le D+2H$.
\end{itemize}
\end{proposition}
\begin{proof}
We order the vertices arbitrarily and initialize the sets by
\[
 V=B_0\supseteq B_1\supseteq\cdots\supseteq B_m,\qquad B_1=\cdots=B_m=\varnothing.
\]
At level $i\in\{1,\ldots,m\}$ we use the current $A,S,R$ defined
as in the statement. A level with $|A|<4q$ requires no action.
Otherwise let $X$ consist of the least vertices in the parts of $R$.
At any level with $|A|\ge4q$ where some rule applies,
we may execute the first applicable rule in the following list.

\begin{itemize}
\item[R1.] If some row crosses more than $H$ parts of $R$, we add
one such vertex to $S$.
\item[R2.] If some row $u$ has $h_R(u,s)>2k^2+2H$ for all
$s\in S$, we add one such $u$ to $S$.
\item[R3.] Suppose $u,v$ in the same part of $T_1(S)$ have
$h_R(u,v)>D+2H$. Each crosses at most $H$ parts, so on at least
$D$ parts the rows disagree everywhere. For the $t$-th use of this
rule at this level, let $Z_t$ consist of the least representatives
of $D$ such parts. We add the set $W_t$ from Lemma~\ref{lem:online}
to $S$.
\end{itemize}

Every insertion propagates by union to $B_{i-1},\ldots,B_1$, with
$B_0$ fixed. A propagation can split parts at a formerly finished
level, so we recheck the rules after each step. In R1 the vertex lies
outside $A$, since $R$ refines $T_1(A)$. In R2 it lies outside $S$.
In R3 the two rows agree on $S$, so $Z_t$ misses $S$, and the probes
must separate the two rows themselves. Thus each step strictly enlarges
its own set. All sets grow monotonically and remain nested. After at
most $mn$ steps no rule applies, giving both claimed bounds on $h_R$.

To bound sizes, let $c_i$ count vertices added at level $i$ by its
own rules, excluding propagation from larger indices. In terms of
the final sizes we claim
\begin{equation}\label{eq:own}
 c_i\le |B_{i-1}|/4.
\end{equation}
If the final $|A|$ is less than $4q$, then $c_i=0$. Otherwise, throughout the process at this fixed level, the successive $R$ refine one another, including after propagations. Every old least representative remains the least element of one of the pieces. Thus all the column sets used are contained in the final $X$ of size $N$, where $|A|\le N\le b|A|$.

\begin{itemize}
\item R1 also adds the vertex to $A$, splitting every crossed part
since the new partition refines both $R$ and the new $T_1(A)$.
At level one this rule can never apply. Each use increases $|R|$
by more than $H$, so there are at most $N/H$ such insertions.
\item The rows added by R2 are pairwise at distance greater than $2k^2$ in ordinary Hamming distance on the final $X$. At the later of two such insertions the earlier row is still in $S$, and together they cross at most $2H$ current parts by priority of R1. Every differing part outside these crossings gives a disagreement at its least representative, retained to the end. Lemma~\ref{lem:static} on the final $X$ bounds this cost by $2aN/q$.
\item Each event of R3 takes place on the current representatives. Every later such pair at this level agrees on every earlier probe, since probes stay in $S$. This remains true under all interleavings and propagations from other levels. Lemma~\ref{lem:online} on the final $X$ bounds this cost by $4\kappa awN/q$.
\end{itemize}

By \eqref{eq:budget} and $N\le b|A|$, the three contributions total at
most $(1/32+1/8)|A|$, proving \eqref{eq:own}. A vertex in $B_i$ was
first inserted at some level of index at least $i$, so
\[
 |B_i|\le\sum_{j=i}^m c_j\le\frac14\sum_{j=i}^m|B_{j-1}|.
\]
We work backwards from $i=m$. If halving holds at every larger
index, the right side is at most $(|B_{i-1}|+2|B_i|)/4$ by a
geometric sum. Rearrangement gives halving at $i$. Thus
$|B_m|\le 2^{-m}n<1$.
\end{proof}

\section{Bounding the width}
\label{sec:width}

\begin{proposition}\label{prop:width}
For the sets of Proposition~\ref{prop:nested}, the sequence
$T_1(B_0),\ldots,T_1(B_m)$ has radius-$r$ width at most
$\max\{4aq,(3M+1)^r\}$, where $M=D+2k^2+4H$.
\end{proposition}
\begin{proof}
The sequence coarsens from singletons to one part by nesting.
Consider the transition from $T_1(A)$ to $Q=T_1(S)$ and let
$R=T_{r+1}(A)$. If $|A|<4q$, even the entire preceding partition
has at most $4aq$ parts, including the case $A=\varnothing$.
Otherwise $S\ne\varnothing$, since at termination R1 is inapplicable and R2
would apply vacuously to an empty $S$. For each $U\in Q$ we choose
$v\in U$ and then $s_U\in S$ with $h_R(v,s_U)\le2k^2+2H$.
The second conclusion of Proposition~\ref{prop:nested} and the
triangle inequality give
\[
 h_R(u,s_U)\le M= D+2k^2+4H \qquad(u\in U).
\]
The open neighbourhood of $s_U$ is a union of parts of $Q$. We predict the entire row of every $u\in U$ by $N(s_U)$. This is a binary prediction on $Q\times Q$, for now possibly asymmetric, differing from each actual row on at most $M$ parts of $R$.

We follow the symmetrization and ball arguments of DMPT
\cite[Lemmas~7.2 and~8.1]{ref6}. Choose one representative per
$R$-part and let $n_U$ count representatives in $U$. Wherever the
predictions for $U,U'$ in opposite directions differ, we replace
both by the majority adjacency among pairs of representatives
between $U$ and $U'$, breaking ties arbitrarily. Fix $U$ and write
$\mathcal D_U$ for the parts where its outgoing prediction changed.
For each $U'\in\mathcal D_U$ at least half the pairs previously
disagreed with that prediction. Each representative in $U$ had at
most $M$ mismatches among all representatives, so
\[
 \tfrac12 n_U\sum_{U'\in\mathcal D_U}n_{U'}\le n_U M .
\]
Thus the changed targets together contain at most $2M$ parts of $R$.
Every vertex now has mismatches in at most $3M$ parts of $R$.

We complement adjacency between distinct vertices for which the
symmetric prediction is one. In the resulting $Q$-flip $J$, every
vertex has neighbours in at most $3M$ parts of $R$. For $1\le j\le r$
consider a part $P$ of $T_{j+1}(A)$ and its parent in $T_j(A)$.
For every other part $P'$ of $T_j(A)$, the rows in $P$ have the
same relation to $P'$ in $G$, either complete, anticomplete or mixed.
Since $T_j(A)$ refines $Q$, the flip is constant on this pair of parent
parts. Thus if $P$ has an edge to $P'$ in $J$, every vertex of $P$
has a neighbour there. As $R$ refines $T_j(A)$, a single vertex of
$P$ bounds the number of such parts by $3M$.

Including the parent, the closed $J$-neighbourhood of $P$ meets at
most $3M+1$ parts of $T_j(A)$. Starting with the $T_{r+1}(A)$-part
of any vertex and iterating $r$ times shows that its radius-$r$
ball meets at most $(3M+1)^r$ parts of $T_1(A)$.
\end{proof}

\begin{proof}[Proof of (TL) $\Rightarrow$ (MW) in Theorem~\ref{th:main}]
Given the desired merge radius $r\ge1$, we apply
Propositions~\ref{prop:nested} and~\ref{prop:width} with partition
radius $6r+1$. The bound depends only on $\mathcal C$ and $r$.
Theorem~\ref{th:conversion} gives the required merge-width bound.
\end{proof}

\section{The dense analogue is translinear}\label{sec:dense}
For a proof allowing a fixed number of copies, see also~\cite{SB}.

We use a variant of the profile--defect decomposition and the bipartite graph
of realized pairs of Sylvester, Zamaraev and Zhukovskii
\cite[Section~1.2]{ref9}. They study small hereditary classes.
Here the profile comes from sampling columns, and the defect measures
disagreement with a representative row of that profile.
We bound the auxiliary graphs by showing that suitable
transductions produce them and that they are weakly sparse.

\begin{proposition}\label{prop:dense}
Every class $\mathcal C$ satisfying (DBE) is translinear.
\end{proposition}

Fix such a class and any class $\mathcal D$ transducible from it.
We may compose further transductions into the original one by
substitution and relativization to a marked domain. In particular
(DBE) still applies. No such transduction can give all bipartite
graphs. Otherwise it would give the class of all 1-subdivisions,
which excludes $K_{2,2}$ and has all cliques as depth-one minors.

The open neighbourhoods in $\mathcal D$ therefore have bounded VC
dimension, say at most $d\ge1$. Indeed, given a shattered set
partitioned into two sides, for each desired cross edge we could
mark a vertex whose trace on the set consists of its endpoints.
Joining opposite sides exactly when they have a marked common
neighbour would then produce every bipartite graph.

\begin{lemma}[Small traces]\label{lem:small}
Fix a first-order incidence relation $\varphi(v,x)$, allowing unary
marks, and an integer $t\ge0$. On any marked set $X$ of $n\ge1$
columns in any graph of $\mathcal D$, there are at most $C_t n$
distinct traces $\{x\in X:\varphi(v,x)\}$ of size at most $t$,
where $C_t$ depends only on $\mathcal D,\varphi,t$.
\end{lemma}
\begin{proof}
Mark the vertices with such traces. Joining two columns when some
marked trace contains both gives a transduction. We claim the
resulting graphs are weakly sparse. This holds for $t<2$, so take
$t\ge2$. Suppose there are disjoint sets of $s$ columns with all
cross pairs joined, for arbitrarily large $s$. Fix one witnessing
vertex per cross pair. For fixed $h$ choose a uniform $h$-subset of
each side independently. The expected number of retained cross pairs
whose witness includes a third retained column is at most
\[
 h^2(t-2)(h-1)/(s-1).
\]
Indeed, conditional on retaining both endpoints, each of at most
$t-2$ other columns of that trace has retention probability at most
$(h-1)/(s-1)$. For large $s$ the expectation is below one, giving
two $h$-sets on whose union every cross pair is witnessed alone.
These witnesses are distinct. A fresh unary mark selecting any
subset of them would realize any prescribed bipartite graph on
the chosen sides, a contradiction.

By (DBE) these column graphs now have bounded expansion, hence
bounded degeneracy, say at most $c$. Each trace considered is a
clique. In a degeneracy order each vertex starts at most $2^c$
cliques by its choice of later neighbours. Including the empty
trace gives at most $1+n2^c$ traces.
\end{proof}

\begin{lemma}[Pairs of equivalence classes]\label{lem:pairs}
Let two fixed first-order formulas with unary marks define equivalence
relations $\sim_1,\sim_2$ on a marked vertex set $Y$ in a graph of
$\mathcal D$. If there are $p_1,p_2$ classes respectively, then
\[
 \big|\{([v]_1,[v]_2):v\in Y\}\big|\le C(p_1+p_2),
\]
where $C$ depends only on $\mathcal D$ and the formulas.
\end{lemma}
\begin{proof}
Choose one representative per class of each relation. First take
disjoint subsets of the two sets of representatives and mark them
as the two sides. Join $u$ on the first side to $v$ on the second
if some $y\in Y$ has $y\sim_1 u$ and $y\sim_2 v$. Using a fresh
unary mark to select witnesses $y$ lets the same transduction
produce every subgraph, since different edges have disjoint sets
of witnesses. Arbitrarily large bicliques would therefore give
all bipartite graphs. By (DBE) we obtain bounded expansion and
hence at most $C_0(p_1+p_2)$ edges for a uniform $C_0$.

To allow overlapping sets of representatives, assign each vertex
independently to one of the two sides by a fair coin. Keep it in
a representative role only if assigned to that side. Each realized
pair with distinct representatives survives with probability $1/4$.
Taking expectations bounds their number by $4C_0(p_1+p_2)$.
The pairs with identical representatives number at most
$\min(p_1,p_2)$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:dense}]
Let $f(n)$ be the maximum number of distinct open neighbourhood
traces on $n$ columns over graphs in $\mathcal D$, with value zero
if there is no such choice. Thus $f(0)\le1$.
For $n\ge1$ with $f(n)>0$, choose a graph and a set $X$ attaining
$f(n)$ and retain one vertex per trace on $X$. Fix an integer $\ell>1$ to be chosen later.
By Lemma~\ref{lem:proj} with sample size $\lfloor n/\ell\rfloor$,
some sample $S$ and choice of representatives give total error at
most $2d\ell f(n)$. Mark $X$, $S$ and the representatives with distinct unary predicates,
and separately mark
the vertices with error at most $4d\ell$, which include at least
half of the retained vertices.

The \emph{profile} of such a vertex $v$ is $N(v)\cap S$.
Writing $u$ for the marked representative of that profile, the
\emph{defect} of $v$ is $(N(v)\triangle N(u))\cap X$. Together they
determine the full trace of $v$ on $X$. Equality of profiles is
first-order definable by agreement on $S$. Defect membership is
also definable by finding the marked representative with that
profile and testing disagreement on a column in $X$. Quantifying
over $X$ then tests equality of defects. These formulas are fixed
independently of $\ell$.

There are at most $f(\lfloor n/\ell\rfloor)$ profiles. By
Lemma~\ref{lem:small} for the defect relation with $t=4d\ell$,
there are at most $C_\ell n$ defects among the marked vertices.
Lemma~\ref{lem:pairs} applied to profile and defect equality yields
\[
 f(n)\le 2C\big(f(\lfloor n/\ell\rfloor)+C_\ell n\big).
\]
The same bound holds trivially if there is no such $X$.
Since $C$ is independent of $\ell$, we can choose $\ell>4C$.
Take $K\ge4CC_\ell$ large enough for $f(n)\le Kn$ at
$1\le n<\ell$. Induction now gives $f(n)\le Kn$ for all $n\ge1$,
since the two terms on the right are each at most $Kn/2$ for
$n\ge\ell$. As $\mathcal D$ was arbitrary, this proves (TL)
and completes the proof of Theorem~\ref{th:main}.
\end{proof}

\Needspace{10\baselineskip}
\section*{Declarations}
\declaration{Formal verification and availability}
The Lean theorem
\texttt{KiwiLean.R399.\allowbreak Translinear.\allowbreak bounded\_merge\_width}
proves (TL) $\Rightarrow$ (MW) in Theorem~\ref{th:main}, uniformly
over the class at each fixed radius. The formal proof includes the
instances of Theorems~A and~B used in this implication. The other implications fall
outside the scope of that declaration.
The \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/formalization/R399-LEAN-SCOPE.md}{formalization notes}
in the \href{https://github.com/aadrianvv/kiwi-math-slopdrop/blob/a2cbd60fc492fa720af9c47481b97e2d5d6dc445/results/graphs-and-algorithms/r399-translinear-merge-width/PROOF.md}{repository copy}~\cite{Archive}
give the precise scope and sources of the Lean proof. They denote
this implication by (4) $\Rightarrow$ (1).

The 43 project modules accompany the manuscript in \path{anc/formalization}.
From the extracted ZIP's root directory, run \texttt{python3 anc/replay.py}
to verify their SHA-256 checksums and replay the proof.

The file \path{anc/chronology.json} contains the earlier text
and the GitHub record of the merge of 14~December 2026
(commit \texttt{3118f7bb25}).

\Needspace{18\baselineskip}
\provenance
This paper adapts the proof in my archive~\cite{Archive}, whose mathematical
texts are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

I asked small swarms of AI agents to identify open problems in
mathematics and try to solve them. OpenAI's GPT-6.3 and GPT-6.2 Astra
agents did most of the work on the proofs, formalized the results in
Lean and drafted and revised the manuscript. I credit the agents with
all the key new ideas. Anthropic's Claude Fable 5.2
reviewed the arguments and the exposition.

I am an MSc student in mathematics and am not affiliated with any
research group. This topic is outside my area of expertise, and I do
not understand most of the arguments in this paper. Nevertheless, I
had independent agents check the arguments line by line and later
had them formalize the implication from translinearity to bounded merge-width in Lean, so I believe that what I present is correct.

Other models helped maintain the repository. \par\smallskip
An earlier draft of this paper appeared in version~4.0.0 of the archive on 31 December 2026 (\doiref{10.5281/zenodo.25844374}).

\funding
I received no external funding for this work and have no competing
interests to declare.\par

\end{document}